\documentclass[10pt,letterpaper]{article}
\usepackage[margin=0.94in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks,pdftitle={Which powers are characteristic functions?},pdfauthor={John Tripodo}]{hyperref}
\newcommand{\topic}[1]{\par\medskip{\large\bfseries #1\par}\nopagebreak}
\begin{document}
\abovedisplayskip=6pt\belowdisplayskip=6pt\abovedisplayshortskip=3pt\belowdisplayshortskip=4pt
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Which powers are characteristic functions?\par}
{\large Dugu\'e's question and the geometry of signed exponents\par}
{\large John Tripodo}
\end{center}
\begin{quotation}\small
\textbf{Abstract.} Every relatively closed additive subset of $(0,\infty)$ containing one is the exact set of positive characteristic powers of a nonvanishing probability characteristic function on the line. This answers a realization question of Albeverio, Gottschalk and Wu originating in work of Dugu\'e. We prove a joint version for any finite number of exponents. For signed powers of positive real bases the additional obstruction is the lineality of the closed cone generated by the prescribed set. We separate forbidden exponents by a coefficient test, then combine the tests by dilation and Baire category.
\end{quotation}

Can a probability law have a convolution square root, admit every power between $1/2$ and $3/4$, and yet fail at $4/5$? In 1951 Dugu\'e [1] asked about the exact set
\[
 [1/2,3/4]\ \cup\ [1,\infty).
\]
The answer is yes. The sum of any two members is at least one, so addition never forces an exponent into the gap. The point of the theorem is that no hidden restriction forces one there either.

For a nonvanishing characteristic function on the line, Albeverio, Gottschalk and Wu [3, Proposition 2.1] proved that its positive power set is relatively closed, is additive and contains one. They asked which such sets occur [3,4]. We prove the converse, even with strictly positive characteristic functions arbitrarily close to one. Dugu\'e also allowed a starting function that fails at exponent one [1,2]. We call such unrestricted bases \emph{free}.

\topic{The classification}
Fix $d\ge1$. Let $g_i:\mathbb R\to\mathbb C$ be continuous, nowhere zero, with $g_i(0)=1$. Let $H_i$ be the unique continuous logarithm vanishing at zero, obtained by lifting along the line. Define
\[
 S(g)=\{t\in\mathbb R^d:\ u\mapsto\exp(\textstyle\sum_i t_i H_i(u))
 \text{ is a probability characteristic function on }\mathbb R\}.
\]
Call such a $t$ a passing parameter. The normalized lift of $e^{iu}$ is $iu$, so every real power passes. Pointwise principal powers can instead be discontinuous. For a prescribed $S\subseteq\mathbb R^d$ let $C$ be the closure of its finite nonnegative linear combinations and $L=C\cap(-C)$.

\textbf{Theorem 1 (signed, free bases).} Strictly positive real bases realize $S(g)=S$ exactly when $S$ is closed, additive and contains both zero and $L$. One may require $\max_i\sup_u |H_i(u)|<\varepsilon$ for any $\varepsilon>0$.

\textbf{Theorem 2 (signed, probability bases).} Requiring each positive real base to be characteristic adds exactly the conditions $e_i\in S$ for all coordinate vectors $e_i$.

\textbf{Theorem 3 (nonnegative exponents).} The sets $S(g)\cap[0,\infty)^d$ are precisely the closed additive subsets of the orthant containing zero. For characteristic bases require also all $e_i$. Both statements allow complex bases and admit positive real witnesses as in Theorem 1.

\textbf{Corollary 4 (one exponent).} The positive power sets of nonvanishing probability characteristic functions are precisely the relatively closed additive subsets of $(0,\infty)$ containing one. For free bases omit the condition at one. Append zero and apply Theorems 2 and 3 with $d=1$.

\textbf{Necessity.} Products correspond to convolution, and zero gives the unit mass at zero. Limits pass by L\'evy's continuity theorem. At fixed $u$, the functional $t\mapsto\sum_i t_i\operatorname{Re} H_i(u)$ is nonpositive on $S(g)$ by the modulus bound, hence on its closed cone. It vanishes on its lineality. For real logs this gives the constant one there. In the orthant $L=\{0\}$.
\topic{Proof strategy}
First remove the directions on which every real logarithm must vanish. Sections 1--4 then separate a single forbidden exponent from all allowed ones by a power series. Its inverse supplies a test that works against every lattice translation. Repetition amplifies the test, and a Poisson multiplier confines the obstruction to a single coefficient. Section 5 makes that coefficient a negative atom on the real line. Section 6 combines all the exclusions by dilation and Baire's theorem.
\newpage\topic{1. Reduction to a cone containing no lines}

For sufficiency assume the conditions of Theorem 1. Since $S$ contains $L$ and is additive, $S+L=S$. On $E=L^\perp$ write $\pi$ for orthogonal projection, $T=\pi S=S\cap E$ by translation invariance, and $D=\overline{\operatorname{cone}(T)}=C\cap E$. The last equality follows by projecting approximating sums and using $C+L=C$. Then $S=\pi^{-1}T$, and $D$ contains no line. If $E=0$ take constant bases one. If $D=\{0\}$ only the outside-cone case below is needed. Otherwise choose a linear functional $\tau$ with $\tau(q)\ge c\|q\|$ on $D$ for some $c>0$. Indeed the compact convex hull of the unit vectors in $D$ omits zero, since a positive dependence would give a line. Separate from zero.

Work with functions $F_q(x)=\exp A(q,x)$ where $x$ is a finite list of variables and $A$ is linear in $q\in E$, entire in $x$, has real Taylor coefficients and vanishes at $x=\mathbf1$. Say $q$ passes if $F_q$ has nonnegative coefficients, hence defines a probability. At any $q$ the coefficients sum to one and the constant term is positive. Cauchy bounds give uniformly summable absolute tails on every fixed polydisk for compact parameter ranges. Products in disjoint variables preserve all common passes and every failure by inspecting degree zero in the other variables. Linearity gives $F_q F_{q'}=F_{q+q'}$ and $F_q F_{-q}=1$.

\topic{2. Induction without a smallest positive element}

For each $g\notin T$ we construct a function passing $T$ and failing at $g$. For $g\notin D$ separate by a linear form $h\ge0$ on $D$ with $h(g)<0$. The Poisson function $\exp(h(q)(x-1))$ suffices by its linear coefficient.

For $g\in D\setminus T$ put $\delta=\operatorname{dist}(g,T)>0$. Choose $M>\tau(g)$ and $0<a<M$ with $(\dim E)a/c<\delta$. Let $P$ be the closed convex cone generated by members of $T$ of height $\tau\le a$. Every point in $P$ lies within $(\dim E)a/c$ of $T$. Indeed by removing linear dependencies a finite conic sum needs at most $\dim E$ terms. Subtract a multiple of a dependence with some positive coefficient until one weight vanishes, and repeat. Round the remaining weights down. The integral sum belongs to $T$ and the discarded norm is at most the asserted bound. Pass to limits.

Set
\[
 K=(T\cap\{a\le\tau\le M\})\ \cup\ (D\cap\{M\le\tau\le2M\}).
\]
This set is compact. It is nonempty since the ray through $g$ meets $\tau=M$. Passing $P$ and $K$ implies passing $T$ by splitting any vector above $2M$ into equal pieces with heights between $M$ and $2M$.

Induct for all $p\in D$ with $\tau(p)<M$ and $\operatorname{dist}(p,T)\ge\delta$, in slabs $ja\le\tau(p)<(j+1)a$ starting at zero. Build a function passing $P$ and $K$ but failing at $p$. For each $s\in K$, either $p-s$ is outside $D$, or $s\in T$ and $p-s$ is in an earlier slab with distance at least $\delta$ since $s+T\subseteq T$. In both cases a function already exists rejecting $p-s$. A negative coefficient persists on a neighborhood. By compactness, multiplying finitely many such functions in disjoint variables gives $F$ passing $P,K$ and rejecting every $p-s$. If $F_p$ already fails, stop.

\topic{3. An explicit test against every translation}

For each $s\in K$ pick $b$ with $[x^b]F_{p-s}<0$. On the full integer lattice use the bounded test
\[
 f_s(w)=-[x^{b-w}]F_{-s}/\|F_{-s}\|_1 ,
\]
where the norm sums absolute coefficients and negative indices have coefficient zero. Under $F_p$ its expectation is $-[x^b]F_{p-s}/\|F_{-s}\|_1>0$. Under $F_s$ translated by \emph{any} integer vector $z$ it equals $-{\bf1}_{z=b}/\|F_{-s}\|_1$, by $F_sF_{-s}=1$. A strictly separating threshold persists near $s$ uniformly in translations by continuity in the coefficient norm. Compactness gives finitely many tests with a common positive margin.

Since $\operatorname{dist}(p,T)\ge\delta$ forces $p\notin P$, choose a linear form $\ell\ge0$ on $P$ with $\ell(p)<0$. Scale so $|\ell|\le\tau$ on $D$. Write $\theta_q=\ell(q)/\tau(q)$ there away from zero. For $r$ variables write $A_q=F_q^{\otimes N}$ for the product in $N$ independent blocks. For large $N$ a finite event $B$ exists in the nonnegative lattice with
\[
 A_p(B)>1/(1-\theta_p),\qquad
 \sup_{s\in K,\,z\in\mathbb Z^{rN}}A_s(B+z)<1/4 .
\]
Require every empirical test average to exceed its threshold. Chebyshev and the union bound give probability tending to one at $p$. Under any translated allowed product one test has low mean in every block, even when translations vary by block. Independence gives the uniform second bound. Truncate to a large finite box retaining the first strict bound.

\newpage\topic{4. Preserving a negative coefficient while repairing higher degrees}

All inequalities on lattice vectors and the maximum of $B$ are coordinatewise. Write $\succeq0$ for nonnegativity of every coefficient. Choose a vector $v\ge\max B$ such that $[0,v-\max B]$ has mass above $3/4$ for all $A_s$, $s\in K$, by uniform tails. Let $V$ mark $v-B$ with coefficients one and zero elsewhere. Set $U_w=1-V_w$ in $[0,v]$. Outside the box put
\[
 U_w=\sup_{s\in K}[x^w](A_s V)\ /\ \min_{s\in K}A_s(0).
\]
Uniform Cauchy bounds make $U$ entire. Outside the box the constant term of $A_s$ alone ensures $[x^w]A_s(U-V)\ge0$. Inside, this coefficient is $A_s([0,w])-2A_s(w-v+B)$. When the second probability is positive, $w\ge v-\max B$, so the box bound and the translation estimate give a lower bound $3/4-2(1/4)>0$. Since $|\theta_s|\le1$ and $A_s V\succeq0$,
\[
 A_s(U+\theta_s V)=A_s(U-V)+(1+\theta_s)A_s V\succeq0\qquad(s\in K).
\]
At the rejected parameter, $[x^v]A_pV=A_p(B)$ and $[x^v]A_pU=A_p([0,v])-A_p(B)$, so
\[
 [x^v]A_p(U+\theta_p V)\le 1-(1-\theta_p)A_p(B)<0 .
\]

With $y$ a fresh variable, set $\xi=yU$ and $\eta=yV$. Multiply $A_q$ by
\[
 \exp\!\left(\frac{\tau(q)}H(e^{H(\xi+\eta)}-1)+(\ell(q)-\tau(q))\eta\right),
 \qquad H=16M .
\]
Normalize at all ones, preserving signs and linearity of the logarithm. On $P$ the linear term in $y$ is $\tau(q)U+\ell(q)V$ in the exponent, and every higher coefficient there is nonnegative. On $K$ write $\lambda=\tau(q)/H\le1/8$, $\alpha=(1-\theta_q)\lambda\in[0,2\lambda]$. Before normalization the multiplier is
\[
 \mathbb E\,\exp(HZ\xi+H(Z-\alpha)\eta),\qquad Z\sim{\rm Poisson}(\lambda).
\]
Treating $\xi,\eta$ as indeterminates, coefficients with positive $\xi$-degree are nonnegative since only $Z\ge1$ contributes. For pure $\eta$-degree $n\ge2$, even the term $Z=1$ offsets any negative $Z=0$ term since
\[
 (\alpha/(1-\alpha))^n\le(8\lambda/3)^2\le(8/9)\lambda.
\]
Thus after substitution only degree one in $y$ requires a test. Its coefficient after multiplication is $\tau(q)A_q(U+\theta_q V)$ before normalization. This passes on $K$ and fails at $p$. Degree zero is unchanged up to scale. The induction is complete.

\topic{5. From a negative coefficient to a real frequency}
For every forbidden parameter there is now a finite block $F_{\pi t}$ with a fixed negative coefficient on a neighborhood. Cover the complement of $S$ by countably many compact balls inside such neighborhoods, using rational centers and radii. Fix one ball $Q$ and its witness index $k$. Write $a_j(t)=[x^j]F_{\pi t}$. Choose one rationally independent real frequency $\omega_i$ per variable. For $0<\rho<1$ form
\[
 B_t(u)=\left|\frac{F_{\pi t}((\rho e^{i\omega_j u})_j)}
 {F_{\pi t}(\rho\mathbf 1)}\right|^2 .
\]
The denominator is positive. The real log is twice the real part of the corresponding difference of exponents. It is continuous, even, zero at zero and linear in $t$. At each basis vector it tends uniformly to zero as $\rho\downarrow0$, by continuity of the exponent at the origin. For $t\in S$, normalization makes the ratio a characteristic function and taking the squared modulus corresponds to subtracting an independent copy.

For $t\in Q$ the absolutely convergent trigonometric series for $B_t$ is the Fourier--Stieltjes transform of a finite discrete signed measure. Independence over the rationals makes its mass at $\omega\cdot k$ equal to
\[
 \frac{\rho^{|k|}}{F_{\pi t}(\rho\mathbf1)^2}
 \left(a_k(t)a_0(t)+\sum_{j\ne0}\rho^{2|j|}a_{k+j}(t)a_j(t)\right).
\]
Here $|j|$ is total degree. The first term in parentheses is uniformly negative by compactness. The rest is bounded in absolute value by $\rho^2\sup_Q(\sum_j|a_j|)^2$. Thus for sufficiently small $\rho$ the mass is negative throughout $Q$. Uniqueness of Fourier transforms of finite measures rules out a probability.

\newpage\topic{6. One family for all forbidden parameters}
Take the complete space of bounded continuous real log tuples vanishing at zero with the maximum uniform norm. The set of tuples passing every $t\in S$ is closed by L\'evy's theorem and contains zero. Within this closed set, failure throughout $Q$ is open. Otherwise a uniformly converging sequence would pass at some $t_n\in Q$ and a convergent subsequence of these parameters would yield a pass in $Q$ at the limit.

This open set is dense. Given any tuple $H$ passing $S$, take the preceding block with log tuple $b$ of arbitrarily small norm. Every $H(u)+b(nu)$ still passes $S$, by convolution and dilation. If each positive integer $n$ admitted a pass at $t_n\in Q$, pass to a subsequence with $t_n\to t\in Q$ and dilate the frequency by $1/n$. The resulting characteristic functions converge pointwise to $\exp(\sum_i t_i b_i(u))$ because $H_i(u/n)\to0$. This function is continuous at zero, contradicting rejection by the block.

Baire's theorem now gives a tuple in the open ball of radius $\varepsilon$ about zero passing $S$ and failing on every forbidden ball. Exponentiating proves Theorem 1. Each coordinate base is characteristic exactly when its unit vector passes. This gives Theorem 2. For Theorem 3 apply the construction to the prescribed set regarded as a subset of the whole parameter space. In the scalar case adjoining zero preserves additivity and closes the set in $\mathbb R$, giving Corollary 4. \hfill$\square$

\topic{Examples and the role of lineality}
Dugu\'e's two examples follow immediately. For any $\alpha>0$, the set $\{m+n\alpha:m,n\in\mathbb N_0\}$ is locally finite, including for irrational $\alpha$. And $[1/2,3/4]\cup[1,\infty)$ is relatively closed and additive since any two members sum to at least one. Both contain one.

The free scalar case also follows by rescaling when the set contains a positive element $a$. For a desired nonnegative domain $S$ containing zero, realize $S/a$ by a positive characteristic function $\phi$ and take $g=\phi^{1/a}$. Then $g^t=\phi^{t/a}$ passes exactly on $S$ among nonnegative powers. For $S=\{0\}$ take $g(u)=\exp(\eta(1-\cos u))$ with $\eta>0$. Every positive power exceeds one at $\pi$.

A joint example shows how the two exponents can interact. There are two positive characteristic functions whose full signed domain is
\[
 \{(x,y)\in[0,\infty)^2:x-\lfloor x\rfloor\le y\}.
\]
Indeed this is the locally finite union over $m\in\mathbb N_0$ of the closed regions $m\le x\le m+1$, $y\ge x-m$. Fractional parts are subadditive, both unit vectors belong, and the cone is pointed. Apply Theorem 2. With $y=0$ only nonnegative integers pass, whereas for $y\ge1$ every nonnegative $x$ passes.

Now take $S=S(g)$ and form $C,L$ from this full signed set. Even for complex bases, $S(g)\cap L$ is a real vector space. Indeed, for $t$ in this intersection, the real part of $\sum_i t_iH_i$ vanishes by the cone argument. A characteristic function of modulus one is that of a point mass (equality in the triangle inequality at all rational frequencies suffices). Its normalized log is $ibu$ for some $b\in\mathbb R$, so every real multiple of $t$ passes. Thus $\mathbb Z\times\mathbb N_0$ is impossible even for complex bases. Its two horizontal unit directions would force the entire axis.

In contrast, $S=\{(x,y):y\ge\sqrt{|x|}\}$ is closed and additive by subadditivity of the square root. Its cone contains every $(x,y)$ with $y>0$ by scaling up into $S$. Only closure adds the nonzero points of the horizontal line $L$, and $S\cap L=\{0\}$. Theorem 1 rules out positive real bases. The point-mass test alone is silent here, since there is no nonzero passing vector on $L$ from which to deduce a whole line. We assert no general complex signed classification.

\newpage
\topic{Relation to earlier work}
The distinction between computing a power set and prescribing it is important. Dugu\'e [1,2] gave examples and asked when closure and addition suffice. Bisgaard and Sasv\'ari [5] studied powers preserving positive definiteness on semigroups with involution, including examples on the real line. For continuous positive normalized bases on the line, Bochner's theorem makes their test exactly the characteristic-function test. Our construction starts with the whole desired set and must exclude every parameter outside it.

For nonvanishing characteristic functions, Albeverio, Gottschalk and Wu [3, Problem 1.3 and Section 4] formulate the inverse question with positive exponents. Their extension to locally compact abelian groups [4] discusses the role of the dual group. Here the frequency space is always the real line, even when the parameter space has dimension $d$.

Letac [6, Section 3, problem (2)] asks a related inverse question for Laplace powers with equality of the natural parameter domains. The bounded continuous logarithms constructed here give no such moment guarantee. Letac, Malouche and Maurer [7] study two independent powers of specified factors. Ishi [8] describes multiparameter positivity for Riesz distributions on homogeneous cones. Ercan [9, Theorem B] restricts local powers for laws on certain algebraic hypersurfaces. These settings impose structure on the factors, the transform or the support. Here the bases are chosen to realize the prescribed domain.

\topic{Formal verification}\begingroup\raggedright
The \href{https://github.com/jjtripodo-lgtm/dugue-power-domains-lean/tree/9ce9dbbf29047f54f4b0a20f5bcaa1ac9ac9b00d}{\texttt{jjtripodo-lgtm/dugue-power-domains-lean}} repository on GitHub contains the proofs at commit \texttt{9ce9dbbf29047f54f4b0a20f5bcaa1ac9ac9b00d}. The six main equivalences use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. In the namespace \texttt{Dugue}, Theorem 1 corresponds to \texttt{Free.classification} and Theorem 2 to \texttt{signed\_law\_iff}. The free and probability cases of Theorem 3 are \texttt{Free.joint} and \texttt{joint\_law\_iff}. For Corollary 4 see \texttt{Free.scalar} and \texttt{dugue}. The Lean 4.36.0 proof minimizes over a compact set of predecessors and uses multiplicative amplification in place of empirical averages. The file \texttt{Challenge.lean} states all six equivalences and the three realizable examples. The proofs are imported by \texttt{Solution.lean}. The logarithm bound follows by taking a smaller budget in the realization theorems.\par\endgroup

\topic{References}
\small
\newcommand{\entry}[2]{\par\hangindent=1.6em\noindent\makebox[1.6em][l]{[#1]}#2\par}
\entry{1}{D. Dugu\'e. Sur certains exemples de d\'ecomposition en arithm\'etique des lois de probabilit\'e. \emph{Ann. Inst. H. Poincar\'e} 12 (1951), 159--169, especially 168--169.}
\entry{2}{D. Dugu\'e. \emph{Arithm\'etique des lois de probabilit\'es}. M\'emorial des Sciences Math\'ematiques 137 (1957), especially 45--46.}
\entry{3}{S. Albeverio, H. Gottschalk and J.-L. Wu. Partly divisible probability distributions. \emph{Forum Math.} 10 (1998), 687--698. arXiv:math/0501183.}
\entry{4}{S. Albeverio, H. Gottschalk and J.-L. Wu. Partly divisible probability measures on locally compact Abelian groups. \emph{Math. Nachr.} 213 (2000), 5--15. arXiv:math/0501185.}
\entry{5}{T. M. Bisgaard and Z. Sasv\'ari. On the positive definiteness of certain functions. \emph{Math. Nachr.} 186 (1997), 81--99. doi:10.1002/mana.3211860105.}
\entry{6}{G. Letac. \emph{Lectures on Natural Exponential Families and Their Variance Functions}. Monografias de Matem\'atica 50, IMPA, Rio de Janeiro, 1992.}
\entry{7}{G. Letac, D. Malouche and S. Maurer. The real powers of the convolution of a negative binomial distribution and a Bernoulli distribution. \emph{Proc. Amer. Math. Soc.} 130 (2002), 2107--2114.}
\entry{8}{H. Ishi. An explicit description of positive Riesz distributions on homogeneous cones. \emph{Proc. Japan Acad. Ser. A Math. Sci.} 74 (1998), 132--134.}
\entry{9}{E. Ercan. Convolution factors and fractional powers on algebraic hypersurfaces. Hexagon preprint 2612.03703v1 (2026).}

\textbf{Disclosure.} The author directed the research and takes responsibility for the paper. ChatGPT and Codex generated substantial portions of the proofs, formalization and exposition. Gemini and Claude provided feedback on drafts.
\end{document}